\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=25mm,top=23mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Subcubic minimum-rank words from a transitive permutation subalphabet},pdfauthor={Xinping Su}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\1}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\Cerny}{\v{C}ern\'y}
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 1pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 1pt}}
\begin{document}
\begin{center}
{\LARGE Subcubic minimum-rank words from a transitive\\[2pt] permutation subalphabet\par}
\vspace{.8em}
{\large Xinping Su}\\[3pt]
Independent researcher, Wuhan, China\\[2pt]
{\small\href{https://orcid.org/0009-0000-5308-3012}{ORCID 0009-0000-5308-3012}\quad
\href{mailto:13124268021@163.com}{13124268021@163.com}}\\[3pt]
28 December 2026
\end{center}
\begin{abstract}
Suppose that the bijective letters of a complete deterministic automaton act transitively on its $n$ states. We prove that the shortest word attaining the minimum possible image size has length $O(n^{41/14}\log^{2/7}(2n))$, with an absolute implied constant. This gives a subcubic reset bound when synchronization is possible. The other letters may have arbitrary ranks, and length counts the original letters. We average over short inverse images of a small set. If none is smaller than the set itself, many disjoint images have little total excess under every short prefix. A second average protects the union of the images with positive excess. The remaining images force a strict increase in the total, contradicting its bound after finitely many steps.
\end{abstract}

\section{Introduction}
The permutation letters of an automaton can carry any one state to any other when they act transitively. They preserve the size of every subset, so the entire decrease in rank must come from the remaining letters. We show that transitivity alone suffices to save a fixed power of the number of states in the cubic bound for attaining minimum rank.

Write $n=|Q|\ge1$ for the size of the state set. The letters of a finite alphabet $A$ are total maps on $Q$. Our convention is $x(uv)=(xu)v$, with $x\varepsilon=x$ for the empty word. Put
\[
 Sw=\{xw:x\in S\},\qquad \rk(w)=|Qw|,\qquad r=\min_{w\in A^*}\rk(w).
\]
A word of rank one resets the automaton. Write $P$ for the set of bijective letters. We say $P$ acts transitively if for every $x,y\in Q$ some $u\in P^*$ has $xu=y$. No inverse generator is supplied free of charge.

\begin{theorem}\label{main}
If $P$ acts transitively, some $w$ with $\rk(w)=r$ satisfies
\begin{equation}\label{power}
 |w|^{14}\le 64\cdot40990^{14}\,n^{41}(1+\lfloor\log_2 n\rfloor)^4.
\end{equation}
In particular, $|w|=O(n^{3-1/14}\log^{2/7}(2n))$ uniformly in the alphabet and in $r$.
\end{theorem}

Ara\'ujo, Cameron and Steinberg~\cite[Problem~12.37]{acs} ask whether transitivity gives the \Cerny{} bound $(n-1)^2$ for synchronization. Theorem~\ref{main} gives a partial answer in order of growth. It leaves both that quadratic target and the proposed $(n-r)^2$ bound for minimum rank~\cite{krv} open in this setting. The constant in~\eqref{power} is intended to make the estimate uniform, and is large even for moderate $n$.

\subsection*{Comparison and proof idea}
In the synchronizing case, Zhu~\cite[Theorem~4]{zhu} proves $2n^2-7n+7$ under the additional assumption that every letter has rank at least $n-1$. The more general Theorem~13 of~\cite{zhu} depends on the length required for a family of cones to stabilize. Thompson~\cite{thompson} obtains the \Cerny{} bound for regular clusters, in particular when a subalphabet generates a regular group on $Q$. Rystsov~\cite[Theorem~4.11]{ryst} treats minimum rank for monoids generated by a regular group and a simple idempotent. Our conclusion does not need regularity, a restricted singular generator, or a bound on the diameter of the group. For comparison, the general reset estimate of Wang and Dong~\cite{wd} has cubic order. Under strong connectivity, the bound in~\cite{third} reaches rank at most $\max\{r,\lfloor n/3\rfloor\}$. Here we go all the way to $r$ even when $r$ is small.

For example, take as permutation letters the adjacent transpositions on $\{1,\ldots,n\}$ with $n\ge4$, and as the only extra letter a map of rank $n-2$. No proper subset of the transpositions acts transitively, since removing one cuts the path into two intervals. Together they generate the symmetric group, which is transitive but not regular. The extra letter violates the rank hypothesis of Zhu's Theorem~4. This automaton synchronizes, since a permutation word can carry any two chosen states to a pair identified by the extra letter. The example separates the hypotheses, without suggesting that this family has large reset thresholds.

Our aim is to eliminate a small fibre of a current word by prepending letters. We first show that a small set admits many short translates whose membership probabilities are approximately uniform. Using only these probabilities, we select disjoint inverse images of the fibre. Assume that no short prefix can shrink it. The total excess of the preimage sizes over their initial sizes then stays small. At each step we average once for the union of all the sets with positive excess. This limits the expected loss on that union while allowing different short words to witness gains on the other sets. A strictly positive expected change, however small, gives a gain of at least one for a single prefix. The integrality of this last step is what makes the iteration short.

\section{Short words testing one set}
For $F\subseteq Q$ write $I_w(F)=\{x:xw\in F\}$, so $I_{uv}=I_u\circ I_v$. A \emph{test} for a nonempty $F$ at accuracy $T\in\mathbb Z_{\ge1}$ is a probability distribution on finitely many words $W$ such that
\begin{equation}\label{test}
 (1-1/T)\frac{|F|}{n}\le \Pr[xW\in F]\le (1+1/T)\frac{|F|}{n}
 \qquad (x\in Q).
\end{equation}
Its cost is the largest length in its support. The same word acts on all the states. The distribution may depend on $F$.

\begin{lemma}\label{orbit}
If $P$ acts transitively and $n<2^d$ for a positive integer $d$, every nonempty $k$-set has a test of cost at most $nTdk$ for each $T\ge 1$.
\end{lemma}
\begin{proof}
For $j\ge0$ let $\mathcal F_j$ consist of the distinct sets $I_w(F)$ with $w\in P^*$ and $|w|\le j$. Put $h_j(x)=|\{S\in\mathcal F_j:x\in S\}|$ and $A_j=\sum_x h_j(x)=k|\mathcal F_j|$. For $a\in P$, the map $S\mapsto I_a(S)$ is injective and takes $\mathcal F_j$ into $\mathcal F_{j+1}$. Thus
\[
 h_{j+1}(x)\ge\max\{h_j(x),h_j(xa)\}.
\]
Follow a simple directed path of permutation letters from a point minimizing $h_j$ to one maximizing it. Each increase along the path is bounded by $h_{j+1}(x)-h_j(x)$ at its starting point. These points are distinct, so
\[
 \max h_j-\min h_j\le A_{j+1}-A_j.
\]
For some $j<nTdk$ one has $nT(A_{j+1}-A_j)\le A_j$. Otherwise, in every block of $nT$ steps the total grows by a factor greater than $(1+1/(nT))^{nT}\ge2$. This contradicts $A_0=k$ and $A_j\le kn^k< k2^{dk}$. At this $j$ take one realizing word per set in $\mathcal F_j$ and weight the sets equally. Each $h_j(x)$ is within $A_j/(nT)$ of its mean $A_j/n$, giving~\eqref{test} upon division by $|\mathcal F_j|$.
\end{proof}

We can always reduce a test to at most $n+1$ words of no greater cost. Its probabilities form a convex combination of the indicator columns of $I_w(F)$ in $\mathbb R^n$. With more than $n+1$ positive weights there is a nonzero linear dependence of the columns whose coefficients sum to zero. Subtract a multiple of those coefficients from the weights, increasing the multiple from zero until a weight vanishes. Iterate. This argument preserves every membership probability.

Here is the general result to which we will apply the lemma. Strong connectivity means that $A^*$ acts transitively, allowing nonbijective letters.

\begin{theorem}\label{supply}
Suppose the automaton is strongly connected. Let $s,d\ge1$ be integers with
\begin{equation}\label{scale}
 64s^{14}d^4\le n.
\end{equation}
For each nonempty $k$-set with $k\le 4(s+1)s^3d$ and every positive integer $T$, suppose a test exists at cost at most $nTdk$. Then some word $w$ of rank $r$ satisfies
\begin{equation}\label{fixed}
 s|w|\le20495 n^3 .
\end{equation}
\end{theorem}
The bound on $k$ allows the second test to be applied to a union. We will never need a test for the entire collection of disjoint sets at once.

\section{A common family of short words}
Write $M_w$ for the zero-one matrix with entry $(x,y)$ equal to one exactly when $xw=y$. A row acts on the left of $M_w$. In particular, the coordinate at $y$ of $\1^{\mathsf T}M_w$ counts the states sent to $y$, where $\1$ is the all-ones column.

\begin{lemma}\label{detect}
In a strongly connected automaton there is a nonempty set $D$ of at most $n$ words of length at most $n$ with the following property. For any $S\subseteq Q$ and any integer $0<k<n/r$, if $|I_b(S)|\ge k$ for every $b\in D$, then $|I_b(S)|> k$ for at least one $b\in D$.
\end{lemma}
\begin{proof}
Consider the spans of the rows $\1^{\mathsf T}M_b$ as the allowed length increases from zero. Equality of successive spans implies invariance under right multiplication by each letter matrix, so the span has stabilized. It starts with dimension one and has dimension at most $n$. Choose $D$ indexing a basis from lengths at most $n$.

If all the counts for $b\in D$ are $k$, the column $\1_S-(k/n)\1$ is orthogonal to this basis, hence $|I_u(S)|=k$ for every word $u$. In particular $|S|=k>0$. Take a word of rank $r$. At least $n/r$ states coalesce at one output. Follow it by a word carrying that output into $S$, a contradiction.
\end{proof}
The set $S$ may be chosen after other words have acted. The family $D$ stays the same. If every count is at least $k$, a uniform choice of $b\in D$ gives an expected count of at least $k+1/n$.

The strict inequality $rk<n$ is essential in this argument. For example, let $Q$ consist of $r$ blocks of $k$ states each. Use permutations that cyclically permute the blocks and cycle the positions within each block, together with a letter mapping each block to its first state. Every word acts bijectively on the set of blocks, so the minimum rank is $r$. For $S$ a whole block every inverse image has size exactly $k=n/r$.

\section{Shrinking one inverse image}\label{shrink}
Assume the hypotheses of Theorem~\ref{supply}. Fix a set $F$ of size $1\le k\le s$ with $rk<n$. Set
\begin{align*}
 G&=s^3d, &J&=4G+1,\\
 T_1&=\lfloor nk/G\rfloor+1,& T_2&=128k^2(k+1)G,\\
 B&=nT_1dk,& C&=nT_2d\cdot 4(k+1)G,\qquad H=B+J(C+n).
\end{align*}
We have $64k^2G\le n$ by~\eqref{scale}. We claim that $|I_w(F)|<k$ for some $|w|\le H$. Suppose to the contrary that
\begin{equation}\label{none}
 |I_w(F)|\ge k\quad\text{whenever }|w|\le H.
\end{equation}

\subsection*{Choosing disjoint inverse images}
Use a test for $F$ at accuracy $T_1$ on at most $n+1$ words $a_i$ of length at most $B$, with weights $\lambda_i$. Write $S_i=I_{a_i}(F)$. For $|u|\le J(C+n)$ define
\[
 e_i(u)=|I_u(S_i)|-k.
\]
These integers are nonnegative by~\eqref{none} applied to $ua_i$. Summing the upper bound in~\eqref{test} at the $n$ points $xu$, counted with multiplicity, gives
\begin{equation}\label{first}
 \sum_i\lambda_i e_i(u)\le k/T_1\le G/n .
\end{equation}
Discard indices with $\lambda_i<1/(2(n+1))$, losing at most half the mass. Also discard $|S_i|>k$, losing at most $G/n$ by~\eqref{first} at $u=\varepsilon$. The remaining sets all have size $k$ and the remaining mass is at least $1/4$.

Choose a maximal disjoint subfamily with index set $I$. Every retained set intersects the union of its members. The probability that the original test produces a set meeting that union is at most $k|I|\cdot 2k/n$ by~\eqref{test} and the union bound. It is at least $1/4$. Together with the weight cutoff and~\eqref{first}, this yields
\begin{equation}\label{bank}
 |I|\ge\frac{n}{8k^2},\qquad E(u):=\sum_{i\in I}e_i(u)
 \le\frac{2(n+1)G}{n}\le4G.
\end{equation}
Fix $I$ from now on. The sets $I_u(S_i)$ remain disjoint under every common prefix $u$.

\subsection*{Gaining one unit}
Let $|u|\le(J-1)(C+n)$. Define the active indices $L=\{i\in I:e_i(u)>0\}$ and set $Y=\bigcup_{i\in L}I_u(S_i)$. From~\eqref{bank} and $64k^2G\le n$,
\begin{equation}\label{active}
 |L|\le4G,\qquad |Y|=k|L|+E(u)\le4(k+1)G,\qquad
 |I\setminus L|\ge n/(16k^2).
\end{equation}
Take an independent uniform $b\in D$ and a word $V$ sampled from a test for $Y$ at accuracy $T_2$. This is allowed by~\eqref{active}, at cost at most $C$. For empty $Y$ take $V=\varepsilon$. For each fixed $b$, disjointness and the lower test inequality at the points $xb$ give
\begin{align*}
 \E_V\sum_{i\in L}\bigl(e_i(bVu)-e_i(u)\bigr)
 &=\E_V|I_{bV}(Y)|-|Y|\\
 &\ge -|Y|/T_2\ge -1/(32k^2).
\end{align*}
For the complementary indices, reverse the order of averaging. Fix $V$. For each $i\in I\setminus L$ apply Lemma~\ref{detect} to $S=I_{Vu}(S_i)$. Every $b\in D$ gives a count at least $k$ by~\eqref{none}, since $|bVua_i|\le H$. At least one gives a larger count. Although this $b$ may depend on $i$, summing the expectations gives
\[
 \E_b\sum_{i\in I\setminus L}\bigl(e_i(bVu)-e_i(u)\bigr)
 \ge |I\setminus L|/n\ge 1/(16k^2).
\]
Consequently the expected change of $E$ is at least $1/(32k^2)>0$. Some pair of words therefore satisfies $E(bVu)\ge E(u)+1$. Each step prepends at most $C+n$ letters. Starting from the empty word and taking $J$ steps gives $E\ge J=4G+1$, contradicting~\eqref{bank}. This proves the claim.

\subsection*{Cost of a decrease}
The first test supplies many sets with a bounded total excess. The second test only concerns the union in~\eqref{active}. Its cost is paid up to $J$ times, whereas the first test is paid for just once. More explicitly, $T_1G\le 2nk$, $J\le5G$, and
\[
 C+n=512nk^2(k+1)^2G^2d+n\le2049nk^4G^2d .
\]
Since $k^2G^4\le s^{14}d^4\le n$, the two contributions satisfy
\[
 GB\le2n^2k^2d,\qquad GJ(C+n)\le10245nk^4G^4d\le10245n^2k^2d.
\]
Thus a strict decrease is possible at cost $H$ with
\begin{equation}\label{price}
 s^3H\le10247n^2k^2 .
\end{equation}
This calculation explains the fourteenth power in~\eqref{scale}. It comes from requiring $k^2G^4$ to fit within $n$ even for $k=s$.

\section{From small fibres to minimum rank}
\begin{proof}[Proof of Theorem~\ref{supply}]
Continue shrinking the actual inverse set, each time prepending a word to the previous one. Its size decreases through at most $k$ positive values, all satisfying the hypotheses of Section~\ref{shrink}. By~\eqref{price}, a word $u$ with $I_u(F)=\varnothing$ exists at cost
\[
 s^3|u|\le10247n^2 k^3 .
\]
Start with $p=\varepsilon$. While $m=\rk(p)>r$ and $sm>n$, choose a smallest nonempty fibre of $p$ as $F$. Then $k\le n/m<s$ and $rk<n$. Emptying this fibre removes its output from $Qup\subseteq Qp$. Replace $p$ by $up$. The cost for this step satisfies
\[
 s^3|u|m^2\le10247 n^2 k(km)^2\le10247s n^4 .
\]
Each rank is charged at most once. For $M=\lfloor n/s\rfloor\ge1$,
\[
 \sum_{m=M+1}^n m^{-2}\le
 \sum_{m=M+1}^n\left(\frac1{m-1}-\frac1m\right)\le\frac1M\le\frac{2s}n.
\]
Thus the prefix steps together cost at most $20494n^3/s$.

If the current image still has more than $r$ elements, it has at most $M$ elements. A word of rank $r$ merges some pair in that image. A shortest word merging this pair has length at most $\binom n2$, as repetition of an unordered pair before the merger would permit deletion of the intervening letters. Append such a word and repeat. At most $M$ steps cost at most $n^3/s$, proving~\eqref{fixed}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $d=1+\lfloor\log_2 n\rfloor$ and let $s$ be the largest nonnegative integer satisfying~\eqref{scale}. For $s>0$, Lemma~\ref{orbit} and Theorem~\ref{supply} give $(s+1)|w|\le2s|w|\le40990 n^3$. For $s=0$, the repeated pair mergers alone cost at most $n^3$, so the same conclusion holds. Maximality gives $n<64(s+1)^{14}d^4$. Multiply the fourteenth power of the length estimate by $64d^4$ and use this last inequality to obtain~\eqref{power}.
\end{proof}

\section{Formal verification and availability}
The \href{https://github.com/piggy20060821/automata-rank-and-compression/tree/6483865a1deaf1b6e3a9f4c1c9c30a0b1f6d109e/transitive-permutation-rank/code}{Lean 4 source at the verified revision} proves the finite bounds. In \texttt{Cerny193.Activity}, \texttt{TestBudget.rank} gives~\eqref{fixed} with any witness word as a target rank, and \texttt{Supply.rank} gives the optimized estimate. The declarations \texttt{transitive\_minimum} and \texttt{transitive\_reset} give~\eqref{power}. The lemma \texttt{to\_ST} passes from the letter hypothesis to injective products. The theorem \texttt{uniform\_subcubic} proves that for every integer $b>0$, one cutoff suffices throughout the class for $b|w|\le n^3$. The following files identify the main interfaces of the proof. All local imports required by the entry point are included.
\begin{center}\small
\begin{tabular}{ll}
\texttt{Marginal150.lean} & Short orbit tests and support reduction\\
\texttt{Detectors193.lean} and \texttt{Activity193.lean} & Detecting rows and the increase of $E$\\
\texttt{Accuracy193.lean} and \texttt{Total193.lean} & Test costs and summation over ranks\\
\texttt{Power193.lean} and \texttt{Threshold193.lean} & Finite bound for minimum rank and reset\\
\texttt{UniformSaving.lean} & Letter hypothesis and uniform limiting claim
\end{tabular}
\end{center}
A separate Python check constructs the rows in Lemma~\ref{detect} by integer elimination. It tests all binary automata on two to four states up to relabelling the first transformation, followed by larger samples and two families of examples. The proof does not depend on this computation.

\paragraph{Author statement.} OpenAI Codex assisted with the mathematical arguments and Lean formalization and generated most of the text. The author reviewed and understood the problem and the main theorem statement. The detailed proofs and the Lean source have not been reviewed by a human.

\end{document}